\documentclass[11pt,letterpaper]{article}
\usepackage[left=0.97in,right=0.97in,top=0.94in,bottom=0.94in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{RGB}{34,48,75}
\definecolor{sea}{RGB}{0,98,100}
\definecolor{pale}{RGB}{232,244,243}
\definecolor{grey}{RGB}{75,89,102}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={},pdfsubject={AI-assisted mathematical research note. Unreviewed.}]{hyperref}
\newcommand{\sect}[1]{\par\medskip\noindent{\color{ink}\large\bfseries #1\par}\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\boxtxt}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\endgroup\par\smallskip}
\newcommand{\heading}[1]{\noindent{\color{ink}\LARGE\bfseries\raggedright #1\par}\medskip}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{10}{10}{8}{8}
\newcommand{\running}{Zero-sum matchings with central omissions}

\hypersetup{pdftitle={Zero-sum matchings with central omissions}}
\begin{document}
\heading{Zero-sum matchings with central omissions}
\noindent{\color{sea}\textsf{Research directed by Cory Neal Bittick}}\par
\noindent{\small\color{grey}\sffamily AI-assisted research note}
\medskip

\noindent\textbf{Abstract.}
Take three equally large subsets of the integers from $-N$ to $N$. Every missing entry must lie in the central interval of radius $\lfloor N/10^6\rfloor$, but the three sets may differ there. For $N\ge18\,000\,000$, zero total is necessary and sufficient for a partition into zero-sum triples with one entry of each color. We construct a small set of auxiliary magnitudes, remove them from an ordinary interval partition and use a permutation to handle every residue of $N$. A Lean proof accompanies the theorem.

\sect{1 \quad Central omissions}
Write $[u,v]$ for an integer interval, $[n]=[1,n]$ and $S(A)=\sum_{x\in A}x$. Equal integers of different colors are distinct entries. A matching uses every colored entry exactly once in rows $(x_0,x_1,x_2)$, with $x_i$ taken from color $i$ and $x_0+x_1+x_2=0$.

\boxtxt{\textbf{Theorem.} Let $N\ge18\,000\,000$ be an integer and let $A_0,A_1,A_2\subseteq[-N,N]$ have equal cardinality. Suppose
\[
           [-N,N]\setminus A_i\ \subseteq\
           [-\lfloor N/10^6\rfloor,\lfloor N/10^6\rfloor]\qquad (i=0,1,2).
\]
A matching exists if and only if
\[
                         S(A_0)+S(A_1)+S(A_2)=0.                 \tag{1}
\]}

Necessity follows by summing the rows. The condition allows, for example, omissions $\{0,1\},\{0,2\},\{0,-3\}$ in the respective colors. At $N=10^{14}$ all $200\,000\,001$ central entries could be missing in each color. There is no claim that the constant or the radius threshold is optimal.

\lead{Proof outline}
Call the nonzero entries left in the central region terminals. Section 2 absorbs them using fresh magnitudes in a larger interval. Sections 3--5 show how to remove the spent magnitudes from an explicit partition. Section 6 treats zeros and combines the constructions at radii divisible by 24. Section 7 permutes the last few magnitudes to handle an arbitrary radius.

\lead{Conventions}
An ordinary triple consists of distinct positive magnitudes satisfying $x+y=z$ up to order. The six placements are the three cyclic rotations of $(x,y,-z)$ and their negatives, so each sign occurs once in each color for every magnitude. When avoiding affine equalities, collect coefficients first. Each nonconstant equality excludes at most one value at its last variable of nonzero coefficient.
\newpage
\heading{2 \quad Centering at the receiving vertices}
\lead{Exchange lemma}
Let $s\ge3$ nonzero entries per color in $[-2k,2k]$ have total zero. Let $F$ be a set of forbidden positive magnitudes containing all their magnitudes. Given a nonnegative integer $\kappa$ with $8(12s+2|F|+2)<\kappa+1$, one can match the terminals together with both signs in every color of $6s$ distinct new magnitudes in $[4k+2\kappa]\setminus F$. Their magnitude sum is even.

Group the terminals in rows by sorting color zero increasingly and color one decreasingly. The range of the pair sums has width at most $4k$, since any difference is a difference of two quantities in $[0,4k]$ up to sign. Sort these sums increasingly and add color two decreasingly. The same bound holds. Write $-B,A$ for the extreme row totals, so $A,B\ge0$ and $A+B\le4k$.

Order the groups by taking a total of opposite weak sign to the running sum (either at zero). This is possible by the zero total. All partial sums stay in $[-B,A]$. Translate them by an integer into $[-2k,2k]$, obtaining $p_i$ after group $i$, with $0\le i<s$. With cyclic indices $p_i-p_{i-1}$ is group $i$'s total, including at $i=0$.

\lead{The graph}
Draw edges $U_i\to V_{i+j}$ for $j=-1,0,1$. Give each edge $e$ the terminal $x_e$ of color $c=j+1$ from the group at its \emph{destination}. Its ends have colors $c+1,c+2$ modulo three and values $a_e,-x_e-a_e$, respectively. Use integer variables $\lambda,\theta_i\in[0,\kappa]$ and set
\[
 a_{i,+1}=p_i+\lambda-\theta_i,\quad
 a_{i,0}=-p_i+\theta_{i-1}+\theta_i-\lambda,\quad a_{i,-1}=-\theta_{i-1}.
\]
The outgoing sum of $a$ is zero. At $V_i$ its incoming sum is
\[
  a_{i-1,+1}+a_{i,0}+a_{i+1,-1}
  =(p_{i-1}+\lambda-\theta_{i-1})+(-p_i+\theta_{i-1}+\theta_i-\lambda)-\theta_i
  =p_{i-1}-p_i .
\] Thus each vertex sees all colors with sum zero, and each end has magnitude at most $Q=4k+2\kappa$.

\lead{Separate all $6s$ end magnitudes}
Forbid $0,\pm F$. Ends on one edge cannot be negatives since $x_e\ne0$, and equality costs a nonconstant equation. On distinct edges the coefficient vectors differ even up to sign. Indeed the diagonal supports $\{\theta_{i-1},\theta_i\}$ are distinct for $s\ge3$. Only the forward edge at $i$ and backward edge at $i+1$ share a singleton local support, and just one uses $\lambda$.

Assign $\lambda$ first. At most $4s$ equations use only it, from those singleton pairs with two ends each and one sign that cancels the local terms. Each $\theta_i$ affects eight ends, hence costs at most $8(12s+2|F|+1)<\kappa+1$ choices. This proves simultaneous avoidance.\par
\lead{Why group at the destination}
The incoming sum uses exactly the three terminals for which the translated prefix increment was computed. Grouping at the source instead would in general change two of those terminals. For example a difference in the forward color across two groups then changes the incoming demand, even if the other shifted color agrees.

\newpage
\heading{3 \quad The ordinary partition}
Each vertex has distinct nonzero magnitudes and sum zero. Its largest magnitude is the sum of the other two. Orient the six placements to include its signed row, and keep the other five. Instead of the omitted rows use the $3s$ edge rows, each with its terminal and both ends. This spends exactly the terminals and all entries at the $6s$ auxiliary magnitudes. Each vertex contributes three magnitudes of even sum. This proves the exchange lemma. \hfill$\square$

\lead{Base on $[24D]$}
Here and below $D\ge2$. We specify the ordinary partition before deleting labels. Start with $(x,U_x,V_x)$ for $1\le x\le2D-2$, where
\[
 U_x=A_x-x/2,\quad V_x=A_x+x/2,\qquad
 A_x=\begin{cases}10D-1/2&x\text{ odd},\\20D-1&x\text{ even}.\end{cases}
\]
The upper labels cover $[9D+1,11D-2]$ and $[19D,21D-2]\setminus\{20D-1\}$. Next take $(L+i,R-i,R-L-2i)$ for $0\le i<r$ in each line of the table.
\begin{center}
\begin{tabular}{@{}crrrl@{}}\toprule
&$L$&$R$&$r$&Differences by pair\\\midrule
1&$11D$&$15D-1$&$D$&$[2D+1,4D-1]$\\
2&$15D+1$&$19D-1$&$D-1$&\\
3&$17D$&$24D-1$&$D$&$[5D+1,7D-1]$\\
4&$16D$&$23D-2$&$D-1$&\\
5&$13D$&$22D-1$&$D$&$[7D+1,9D-1]$\\
6&$4D+1$&$13D-1$&$D-1$&\\\bottomrule
\end{tabular}
\end{center}
Finally add the five triples
\[
\begin{gathered}
 (2D-1,18D,20D-1),\quad (2D,5D,7D),\quad (4D,17D-1,21D-1),\\
 (9D,15D,24D),\quad (11D-1,12D,23D-1).
\end{gathered}
\]
Indeed sorting the endpoint intervals $[L,L+r-1]$, $[R-r+1,R]$ together with the indicated differences and initial labels leaves just these fifteen distinct labels.

\newpage
\heading{4 \quad Sparse deletion with protected rows}
\boxtxt{\textbf{Lemma.} Let $P$ be any union of triples from Section 3, and let $W\subseteq[Q]\setminus P$ have size $n$ divisible by three and even sum. Write $w=|P|+n+1$. If
\[
                  Q\ge96w,\qquad 2D-2\ge 2Q+800w,
\]
then $[24D]\setminus(P\cup W)$ has an ordinary partition.}

Drop the rows of $P$. Every index $x\in[2D-2]\setminus P$ still has its row. To \emph{erase} a set of such indices means to cover its upper labels while freeing the indices themselves. If $n=0$ we are done.

\lead{Two erasures}
For odd $a,b$ with $c=a+b$, replace the three initial rows by $(U_a,U_b,U_c)$ and $(V_a,V_b,V_c)$. For $p+r=q$ with $p,q$ odd use $(V_p,U_q,U_r)$ and $(U_p,V_q,V_r)$. These follow from $2(10D-1/2)=20D-1$. Thus any ordinary triple with two odds can be erased.

For the first triple $a,b,c$ suppose also that their doubles are available, all six indices distinct. Erase $a,b,c$ and remove the three rows of their doubles. With $E=20D-1$ insert
\[
                (a,E-c,E-b),\quad(b,E+a,E+c),\quad(c,E-a,E+b).
\]
This uses all upper labels of the doubles and restores $a,b,c$, thus erasing just their doubles.

\lead{Arrange the groups}
Pair odd labels of $W$ with one even label per pair as long as possible. The odd count is even. If only odds remain, their number is divisible by six. For each six add one fresh ordinary triple of evens and make three mixed groups. If only evens remain, split them into triples. Keep those of sum $2\bmod4$. In each other triple order the labels $x,y,z$ so $x\equiv y$ and $z\equiv0\bmod4$. Add an ordinary triple $(a,a+4,2a+4)$ with $a\equiv2-x\bmod4$. Both $(x,a,z)$ and $(y,a+4,2a+4)$ now have sum $2\bmod4$.

At most $n/3$ additions give at most $2n/3$ groups. Use
\[
        a=32w+8i-4+\delta,\qquad i\in[2w],\quad\delta\in\{0,2\}.
\]
Choose $\delta$ for the required residue, or zero if free. For fixed $\delta$ the triples are disjoint across $i$. The first two entries are at most $48w+2<64w$ and the last is above $64w$ but at most $96w$. Fewer than $2w$ labels are forbidden, including $P,W$ and earlier additions. Each rules out at most one $i$.

\newpage
\heading{5 \quad Local trades and bounds}
An ordinary group must be mixed, since three even ordinary labels sum to $0\bmod4$. Erase it directly. Otherwise write it as $(x,y,z)$ with $z$ even and $x,y$ of the same parity. Put
\[
       L=(x+y+z)/2,\qquad h'=L-x,\qquad l=L-y,\qquad h'+l=z .
\]
Both $h',l$ are nonzero and are odd for an all-even group. With integers $1\le\alpha,\beta\le400w$ set
\[
              r=L+\alpha,\qquad s'=\max(0,l)+\beta,\qquad t=r+s'.
\]
For all-even groups take $r,s'\equiv2\pmod4$ and use the three halves as auxiliary indices too. For mixed groups take $r$ and $s'+h'$ odd. Each variable has at least $100w$ choices. If mixed, $r$ is odd, so $(r,s',t)$ has two odds. Otherwise $r/2,s'/2$ are odd. Apply the corresponding erasure rule to free $r,s',t$. Use six further indices
\[
         u=r-h',\quad v'=r-L,\quad g=s'-l,\quad b'=s'+h',\quad
         f=t-l,\quad z'=t-L .
\]
Erase and insert the following rows, with distinctness justified below.
\[
\begin{array}{llll}
\text{Erase}&(x,v',u)&(y,z',f)&(z,g,b')\\
\text{Insert}&(s',v',z')&(r,g,f)&(u,b',t).
\end{array}
\]
Indeed $u-v'=x$, $f-z'=y$, $b'-g=z$. Both $g,b'$ are odd. The other two erasures have odd differences or, in the all-even case, two odd auxiliary labels each. The insertions follow by substitution and leave only $x,y,z$ free.

\lead{Availability}
All auxiliary indices lie in $[1,2Q+800w]$. In particular $u=x+\alpha$, $v'=\alpha$, $g=\max(0,-l)+\beta$, $b'=\max(h',z)+\beta$, $t=\max(L,x+z)+\alpha+\beta$, $f=\max(L,y)+\alpha+\beta$ and $z'=s'+\alpha$. The three lists
\[
                       (r,u,v'),\quad(s',g,b'),\quad(t,z',f)
\]
have distinct slope vectors across lists and distinct offsets within each, by $h'l\ne0$ and positivity of $x,y,z$. Optional halves have new, mutually distinct slopes. Forbid $P$, all group labels, and at most twelve auxiliary indices per earlier group, in total at most $|P|+2n+8n\le10w$. Collect coefficients before assigning $\alpha$ first. For instance $z'=b'$ already forbids $\alpha=h'$, since $\beta$ cancels. With $(x,y,z)=(1,3,6)$ the choice $\alpha=4$ would fail for every $\beta$. Each variable affects at most eight indices. Avoiding the forbidden set and all internal collisions costs per variable at most
\[
                   80w+\binom{12}{2}<100w \qquad(w\ge4).
\]
Across all groups this uses every auxiliary index once and frees the group labels. Restore the added triples on their freed labels. Exactly $W$ remains deleted outside $P$. \hfill$\square$

\newpage
\heading{6 \quad Central omissions}
\lead{Radii divisible by 24}
First suppose $N=24D$, $M\ge12$, $12\mid M$ and $D\ge6500M$. We prove sufficiency under (1) if all holes satisfy $|x|\le M-3$. Reserve $Z=[M]$. Both signs of the last three magnitudes are present in all three colors. Outside $[-M,M]$ each color is a complete signed interval. Removing it temporarily preserves balance and leaves at least six entries per color.

Handle zero in color order. If zero occurs in color $i$, match it with $M-2+i$ and its negative in the other two colors. The three magnitudes are distinct. Each such step removes one entry of each color and preserves the sum. The remaining lists in $[-M,M]$ have common length $3\le s\le2M$, contain no zero and have total zero.

Apply the terminal exchange of Sections 2--3 with $k=M$ and $\kappa=220M$. It uses only the bound $2k$ on the terminal magnitudes and their color counts and total, with the forbidden magnitudes given by $Z$. Even charging zero twice, the number of exclusions per local variable is at most
\[
               16(6s+M+1)\le208M+16<220M+1,
\]
and $4s$ suffices for the first variable. We obtain $6s$ distinct fresh magnitudes in $[444M]\setminus Z$. The exchange uses all signs of those magnitudes in every color and exactly the remaining terminal entries.

\lead{Deleting the spent labels}
Let $W$ consist of $Z$ and the $6s$ new magnitudes. Its size is divisible by three and its sum is even, since $12\mid M$ and every vertex has even magnitude sum. For the deletion lemma enlarge the containing interval to $Q=1260M$. Then $w=|W|+1\le13M+1$ gives
\[
  Q-96w\ge12M-96,\qquad
  2D-2-2Q-800w\ge80M-802 .
\]
Both are positive for $M\ge12$. Six placements of every resulting ordinary row cover the intact unused part. This proves the divisible-radius assertion, independently of Sections 2--4.

\boxtxt{\textbf{Smallest parameter check.} At $M=12,D=78\,000$ the radius is $1\,872\,000$. With $s=24$, the three margins in the local choice, deletion capacity and width inequalities are respectively $129$, $48$ and $158$.}

\newpage
\heading{7 \quad Removing the radius restriction}
For the general radius put $a=\lceil\lfloor N/10^6\rfloor/2\rceil\ge9$, so $10^6(2a-1)\le N$ and every hole has magnitude at most $2a$. Choose the unique $L\in[12a+8,12a+31]$ congruent to $N$ modulo $24$. Write
\[
                 L=2t+z,\quad t=2p+e,\quad z,e\in\{0,1\}.
\]
Thus $3a+2\le p\le3a+7$. Put $R=N-L=24D$. We have $D\ge6500(12a)$, because $10^6(2a-1)-12a-31\ge24\cdot6500\cdot12a$ for $a\ge9$.

\lead{A permutation on the last $L$ magnitudes}
On local indices $[L]$ take the transpositions $i\leftrightarrow h_i=t+z+f(i)$ for $i\in[t]$, where
\[
        f(i)=\begin{cases}2i&i\le p,\\2(i-p)-1&i>p.\end{cases}
\]
The first part exhausts the evens of $[t]$, the second the odds. The displacements $f(i)-i$ are $1,\ldots,p$ and $-p,\ldots,e-1$, all distinct. Thus the transpositions give different positive lengths in $[p+e+z,3p+e+z]$, each used once in each direction.

If $z=1$, the only unassigned site is $c=t+1$. Insert it into the forward arrow at $i=p+a+1$ by sending $i$ to $c$ and $c$ to $h_i$. The single positive displacement splits into
\[
                     c-i=p+e-a,\qquad h_i-c=2a+1.
\]
They are distinct and smaller than $p+e+1$. All signed displacements of the resulting permutation $\pi$ are distinct and have absolute values in $[2a+1,12a-3]$, since $3p+e+z\le9a+23\le12a-3$.

\lead{Spend the tail}
Use the three cyclic rotations of each row
\[
             (R+i,\ -R-\pi(i),\ \pi(i)-i)\qquad(i\in[L]).
\]
These use both signs of the top $L$ magnitudes once per color and one copy of each signed displacement per color. Those low entries are present. Equal sizes and (1) persist, and all remaining omissions in $[-R,R]$ lie in $[-12a+3,12a-3]$. Apply the preceding page with $M=12a$. This proves the theorem. \hfill$\square$

\lead{Classical ingredients}
For $z=e=0$ the pairs above are the reflection of [1, Theorem 31, Table 5] at defect $p$. For $z=0,e=1$ the length set is the classical minimum-order Langford interval $[p+1,3p+1]$. The use here is to remove a boundary strip with an optional midpoint.

\newpage
\heading{8 \quad Comparison with other matching results}
\lead{Shifted differences}
Put $m=2N+1$. The positions and required differences
\[
     X=N+1-A_0,\qquad Y=m+N+1+A_1,\qquad D=m-A_2
\]
encode the same problem. In a zero-sum row the position difference is $m-x_2$. Conversely (1) gives $S(D)=S(Y)-S(X)$, the largest possible sum of absolute differences of a pairing of $X\cup Y$. To attain it every pair crosses from $X$ to $Y$, since all of $X$ lies below $Y$. This is the extremal-pairing argument used by Nordh [4, Section 2].

For pairs, [2, Theorem 3.1] assumes a set of sites in $[2b]$ and distinct differences in $[b]$, twice as many sites as differences, at least $(1-\delta)b$ differences, a lattice condition and sufficiently large $b$. Already for full input here $D=[N+1,3N+1]$ has density tending to $2/3$ in its shortest enclosing initial interval.

In fact every valid fixed $\delta$ there satisfies $\delta<1/3$. Take $b=6s$, sites $[8s]$ and differences $[2s+1,6s]$. Both odd counts $4s,2s$ are even, so the lattice condition holds. Indeed [2, Definition 2.1] at $k=2$ gives the lattice generated by $2(1,-1)$, and the odd profile difference is $2s$. Yet the differences sum to $16s^2+2s>(4s)^2$, beyond the maximum on $[8s]$. Thus the direct substitution eventually misses every such guarantee.

\lead{Finite groups and integer equality}
Lu, Wang and Zhang [3, Theorem 1.3] use finite groups of sufficiently large order $q$ for fixed $\varepsilon>0$, equal sizes at least $(\rho_p+\varepsilon)q$, and the sum condition in the abelianization. For the least prime divisor $p$ and $j=\lceil2(p-1)/3\rceil$ their threshold is
\[
                \rho_p=\frac{3j(j+1)}{2p(3j-p+1)} .
\]
For the cyclic substitution $A_0+A_1=-A_2$ in each row, any $q>3N$ prevents wrapping. But $(2N+1)/q\le\rho_p$ throughout that range. Indeed $\rho_3=3/4$, and for $p\equiv1,2\bmod3$ the excess over $2/3$ is $1/(3p)$ and $(p-1)/(3p^2)$ respectively. For $q\ge3N+2$ the density is below $2/3$. At $q=3N+1$ its excess is $1/(3q)$. If $p\equiv2\bmod3$ then $q\ge2p$, which suffices.

A smaller modulus can allow opposite wraps despite (1). At $q=2N+1$ take all rows $(x,x,[-2x]_q)$ for $x\in[-N,N]$, with centered representatives. They permute each color, but at $x=\pm N$ the integer sum is $\pm q$. This rules out automatic lifting of a returned modular matching. It does not rule out other reductions.

\newpage
\heading{9 \quad Verification and sources}
\lead{Verification}
The accompanying Lean proof starts with three lists of pairwise distinct integers, each in the stated band. It assumes equal lengths and the presence of every outer entry. The conclusion requires a list of rows of integer sum zero, with each coordinate list a permutation of the corresponding input. The formal equivalence uses the total sum as the only additional feasibility test. The proof uses Lean's standard library and does not assume a matching theorem, a preprint or a certificate from a search.

In Section 4 the available second entry can reach $48w+2$. For $w=4,i=8,\delta=2$ the triple is $(190,194,384)$. In Section 5 a collision can involve a variable whose coefficient cancels, which is why exclusions are assigned after collecting coefficients. These checks concern the construction. No finite computation supplies the theorem's universal quantifier.

\lead{Context}
The edge exchange and sparse deletion arose in a broader study of arbitrary omissions. Here they give a self-contained proof for central omissions. The even-length pairs of Section 7 use earlier extremal Skolem and minimum-order Langford constructions [1,5]. The signed one-hole problem [6] partitions one signed set into triples and has its own congruence conditions. Section 8 compares direct substitutions. These observations leave prior equivalence through other reductions open.

\lead{Contributions}
Research directed by Cory Neal Bittick. AI systems including OpenAI Codex developed the mathematics, proofs, code and text. A separate AI referee challenged the central reduction and contributed the tail construction. An independent AI proof-development pass implemented the terminal exchange. Human review, authorship responsibility and historical priority remain open.

\sect{References}
{\small\raggedright\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
[1] G. Nordh, \href{https://doi.org/10.1016/j.disc.2006.12.003}{\emph{Perfect Skolem sets}}, Discrete Math. 308 (2008), 1653--1664. \href{https://gustavnordh.com/perfskolfinal.pdf}{Author version}, Corollary 18, Conjecture 19, Theorems 29 and 31.\par
[2] H. Grochowski, J. Grytczuk and J. Przyby\l o, \emph{Perfect rhythmic tilings}, \arx{2612.27446v1}, 16 December 2026. Definition 2.1 and Theorem 3.1.\par
[3] W. Lu, G. Wang and Z. Zhang, \emph{A dense Hall--Paige conjecture}, \arx{2612.44549v1}, 28 December 2026. Theorem 1.3.\par
[4] G. Nordh, \href{https://gustavnordh.com/multiskolemnpcdraft.pdf}{\emph{A note on the hardness of Skolem-type sequences}}, author version, Section 2.\par
[5] J. E. Simpson, \href{https://doi.org/10.1016/0012-365X(83)90008-0}{\emph{Langford sequences: perfect and hooked}}, Discrete Math. 44 (1983), 97--104.\par
[6] M. Cerrato, \emph{Zero-sum triples in $\{\pm1,\ldots,\pm m\}\setminus\{\pm b\}$: the case $3\mid b$}, \arx{2612.11127v1}, 2026.\par
}
\end{document}